\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor,hyperref,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdftitle={Parity of constant terms of reciprocal divisor-sum series},
pdfauthor={Daniel Cahill (research direction); AI-assisted proof, formalization and manuscript}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\F}{\mathbb F_2}
\begin{document}
\begin{center}
  {\LARGE\bfseries\color{ink} Parity of constant terms\\[3pt]
  of reciprocal divisor-sum series}\\[10pt]
  {\large A proof of Barry Brent's Conjecture 8}\\[7pt]
  Daniel Cahill (research direction)\\
  {\small AI-assisted mathematical proof, formalization and manuscript}\\
  \vspace{4pt}{\small\color{accent} 30 December 2026}
\end{center}
\begin{abstract}
Let \(f_r(x)=\sum_{k\ge1}\sigma_r(k)x^k\), where
\(\sigma_r(k)=\sum_{d\mid k}d^r\) is the sum over positive divisors.
Barry Brent conjectured that the constant term of \(f_0(x)^{-n}\)
is odd precisely when \(3\mid n\), and that the constant term of
\(f_1(x)^{-n}\) is odd for every positive \(n\).
We prove both assertions by elementary divisor pairing,
formal differentiation and Frobenius in characteristic two.
The proof gives exact recurrences for every exponent and uses no
analytic convergence or finite verification as a substitute for induction.
A companion Lean 4 project formalizes the literal integer Laurent series,
their unique reciprocals, and both parity statements.
\end{abstract}
\section{The conjecture and the integral setting}
For \(r\in\mathbb Z_{\ge0}\), write
\[
  f_r(x)=\sum_{k=1}^{\infty}\sigma_r(k)x^k,\qquad
  \sigma_r(k)=\sum_{\substack{d\mid k\\d>0}}d^r.
\]
Let \(\CT\) denote the coefficient of \(x^0\) in a formal Laurent series.
In Section 7 of his preprint \cite[Conjecture 8]{brent}, Brent asks for the
parity of constant terms of reciprocals of the divisor-count and
divisor-sum series.
\begin{theorem}[Brent's Conjecture 8]\label{thm:main}
For every positive integer \(n\),
\[
 \CT(f_0(x)^{-n})\text{ is odd}\quad\Longleftrightarrow\quad 3\mid n,
 \qquad
 \CT(f_1(x)^{-n})\text{ is odd}.
\]
\end{theorem}
The two clauses are proved together. No assertion is made for other
divisor functions or for the distinct \(p\)-adic conjectures in \cite{brent}.

Because \(\sigma_r(1)=1\), write \(f_r(x)=xU_r(x)\), where
\[
 U_r(x)=\sum_{j\ge0}\sigma_r(j+1)x^j
 \in 1+x\mathbb Z[[x]].
\]
The inverse \(H_r=U_r^{-1}\) exists uniquely in \(\mathbb Z[[x]]\):
successive coefficients of \(U_rH_r=1\) determine the coefficients
of \(H_r\) using only integer addition and multiplication. Consequently
\(x^{-1}H_r\in\mathbb Z((x))\) is the unique reciprocal of \(f_r\).
For every \(n\ge0\), its constant term is
\begin{equation}\label{eq:ct}
 \CT(f_r^{-n})=[x^n]H_r^n .
\end{equation}
Coefficientwise reduction \(\mathbb Z[[x]]\to\F[[x]]\) is a ring
homomorphism; the image of \(H_r\) remains the unique inverse
of the image of \(U_r\). In particular \eqref{eq:ct} commutes with
reduction. We use lowercase \(u_r,h_r\) for the reduced series.

\section{Divisor parity and two differential identities}
Write \(F=xu_0\) and \(G=xu_1\) in \(\F[[x]]\).
\begin{lemma}\label{lem:div}
The reduced generating functions satisfy
\[
 F(x)=\sum_{m\ge1}x^{m^2},\qquad G=F+F^2.
\]
\end{lemma}
\begin{proof}
Pair the positive divisors of \(k>0\) by the involution
\(d\mapsto k/d\). Every nonfixed pair contributes zero to
\(\sigma_0(k)\) modulo two. A fixed point exists exactly when
\(k\) is a square, and is unique in that case. Equivalently one may perform
this pairing on the finite set of ordered pairs \((a,b)\) with \(ab=k\),
using the swap involution. This proves the first assertion.

Modulo two, \(\sigma_1(k)\) counts the odd positive divisors of \(k\).
The even divisors, if \(k\) is even, are exactly \(2d\) with
\(d\mid k/2\), and the correspondence is bijective. If \(k\) is odd
there are none. Thus in \(\F\) one has
\[
 \sigma_1(k)=\sigma_0(k)+
 \begin{cases}
  \sigma_0(k/2),&2\mid k,\\
  0,&2\nmid k.
 \end{cases}
\]
Frobenius squaring doubles exponents of a formal power series over \(\F\).
The coefficient of \(x^k\) in \(F^2\) is therefore the second term.
This gives \(G=F+F^2\), with zero constant terms on both sides.
\end{proof}
For later use the exact coefficient form of Frobenius is
\begin{equation}\label{eq:frob}
 [x^k]B(x)^2=
 \begin{cases}
 [x^{k/2}]B(x),&2\mid k,\\
 0,&2\nmid k,
 \end{cases}
 \quad B\in\F[[x]].
\end{equation}
It follows either by pairing the two symmetric terms of the coefficient
convolution, or by truncating above degree \(k\) and applying the polynomial
Frobenius identity. Both arguments are valid for formal series.

\begin{lemma}\label{lem:diff}
The following identities hold as equalities of formal power series:
\[
 xF'=F+F^4,\qquad xG'=G+G^2.
\]
Consequently
\begin{equation}\label{eq:normalized}
 u_0'=x^2u_0^4,\qquad u_1'=u_1^2.
\end{equation}
\end{lemma}
\begin{proof}
The operator \(x\,d/dx\) retains precisely the terms with odd exponent
over \(\F\). By Lemma~\ref{lem:div},
the omitted terms in \(F\) are
\(\sum_{j\ge1}x^{(2j)^2}=F^4\), using \eqref{eq:frob} twice.
Hence \(xF'=F+F^4\). The derivative of a square vanishes, so
\[
 xG'=xF'=F+F^4
      =(F+F^2)+(F+F^2)^2=G+G^2.
\]
Now substitute \(F=xu_0\) and \(G=xu_1\).
The product rule gives
\[
 xF'=xu_0+x^2u_0',\quad
 xG'=xu_1+x^2u_1'.
\]
Cancel the equal first terms in the preceding identities and then cancel
\(x^2\). Multiplication by \(x^2\) is injective on formal power series,
since it shifts all coefficients. This proves \eqref{eq:normalized}.
\end{proof}

\section{Exact recurrences for the reciprocal constant terms}
We now work entirely over \(\F\), and set
\[
 A_r(n)=[x^n]h_r^n,\qquad h_r u_r=1,\quad r\in\{0,1\}.
\]
Differentiating \(h_ru_r=1\) gives
\(h_r'=-h_r^2u_r'=h_r^2u_r'\) in characteristic two.
By \eqref{eq:normalized},
\begin{equation}\label{eq:hd}
 h_0'=x^2 u_0^2,\qquad h_1'=1.
\end{equation}
These equations use the inverse relation \(h_ru_r=1\), not a
conjectural identity involving reciprocal coefficients.

For even \(n=2m\), \eqref{eq:frob} gives, for either \(r\),
\begin{equation}\label{eq:even}
 A_r(2m)=A_r(m).
\end{equation}
For an odd positive integer \(n\), the derivative of \(h_r^n\)
is \(h_r^{n-1}h_r'\), because \(n=1\) as a scalar in \(\F\).
Taking the coefficient of \(x^{n-1}\) in that derivative equals taking
the coefficient of \(x^n\) in \(h_r^n\), by the same scalar identity.
Equation \eqref{eq:hd} therefore yields
\begin{align}
 A_0(1)&=0, \label{eq:first}\\
 A_0(n)&=A_0(n-3) &&(n\ge3,\ n\textrm{ odd}),\label{eq:odd0}\\
 A_1(n)&=A_1(n-1) &&(n>0,\ n\textrm{ odd}).\label{eq:odd1}
\end{align}
For \eqref{eq:first}, the constant term of \(h_0'=x^2u_0^2\)
is zero.
For \eqref{eq:odd0}, compute
\[
 (h_0^n)'=x^2h_0^{n-1}u_0^2=x^2h_0^{n-3},
\]
using \(h_0^2u_0^2=1\), and extract the coefficient of
\(x^{n-1}\). For \eqref{eq:odd1}, simply use \(h_1'=1\).
Every step involves exact coefficient arithmetic in a formal power series.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since \(h_r^0=1\), \(A_r(0)=1\).
For \(r=0\), strong induction gives \(A_0(n)=1\) if and only if
\(3\mid n\) for all \(n\ge0\).
The base \(n=0\) is true and \(n=1\) is \eqref{eq:first}.
If \(n>0\) is even, \eqref{eq:even} reduces to \(n/2<n\) and
\(3\mid n\) if and only if \(3\mid n/2\).
If \(n\ge3\) is odd, \eqref{eq:odd0} reduces to \(n-3<n\),
with divisibility by three unchanged. These cases are exhaustive.
For \(r=1\), induction using \eqref{eq:even} and \eqref{eq:odd1}
shows \(A_1(n)=1\) for all \(n\ge0\).
Finally, \eqref{eq:ct} identifies each \(A_r(n)\) with the reduction
of the integer constant term. An integer is odd exactly when its image
in \(\F\) is \(1\), proving both clauses for all positive \(n\).
\end{proof}
\section{Formal verification and scope}
The companion Lean project uses Lean 4.19.0 and Mathlib \cite{mathlib}
commit\\
\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}.
The literal divisor sums are finite sums over \texttt{Nat.divisors}.
The divisor-pair involution uses
\texttt{Nat.divisorsAntidiagonal}. The proof also constructs the
even-divisor bijection explicitly. The formal Frobenius coefficient rule uses exact
truncation to polynomials, whose expansion identity is available
in Mathlib. Formal differentiation is Mathlib's ordinary power-series
derivation. The proof does not rely on an unformalized Laurent
differentiation rule.

The integer generating function and its reciprocal are actual elements of
\(\mathbb Z((x))\), represented by Hahn series with integer exponents and
coefficients. The source proves both their inverse relation and uniqueness
of the reciprocal, and proves \eqref{eq:ct} by the coefficient rule for
multiplication by a single monomial. It then identifies reduction of the
actual integral constant term with the normalized characteristic-two
coefficient. The final theorem is
\texttt{ZNEW06.Brent\_Conjecture8}.
The reproduction project includes exact toolchain pins and fresh
clean-build, direct source-check, and separate import-check logs. Both
Lean checks use trust level zero; the final theorem and the ten audited
supporting results depend only on \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}. No arbitrary finite
truncation or assumed parity pattern is used for the final theorem.
An independent script verifies the literal coefficient arithmetic for
additional finite examples; it is supplementary evidence, not a
dependency of the proof.

\paragraph{Priority and AI disclosure.}
The original conjecture and its numerical motivation are due to Barry
Brent \cite{brent}. His public experimental notebooks \cite{data}
provide prior finite computations, and the later draft dated 11 July 2023
in the same repository still poses both assertions as conjectures.
No matching earlier complete proof was identified in the literature and
public research collections checked through 30 December 2026; this
search is not exhaustive and historical priority remains provisional.
Research direction was supplied by Daniel Cahill; the mathematical
derivation, formal code, verification and manuscript were developed with
AI assistance. The formal verification is a mathematical certificate of
the stated formal result, not a claim of independent human peer review.


\begin{thebibliography}{9}
\bibitem{brent}
B.~Brent, \emph{On the constant terms of certain Laurent series},
Preprints.org, version 6, 29 June 2023, Section 7, Conjecture 8.
\href{https://doi.org/10.20944/preprints202306.1164.v6}{doi:10.20944/preprints202306.1164.v6}.
\bibitem{data}
B.~Brent, public experimental repository accompanying the preprint,
\href{https://github.com/barry314159a/NewmanShanks/tree/main/conjectures\%26remarks/conjecture\%208}{NewmanShanks, Conjecture 8 notebooks},
May 2023; later draft dated 11 July 2023, \href{https://github.com/barry314159a/NewmanShanks/tree/abe7931ffa705cf85a48df811877f842534ce803}{repository revision}.
\bibitem{mathlib}
The mathlib Community,
\emph{The Lean mathematical library},
Proceedings of the 9th ACM SIGPLAN International Conference on
Certified Programs and Proofs (2020), 367--381.
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\end{thebibliography}
\end{document}